\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tabularx,array,tikz,mathtools,enumitem}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{blueink}{inkblue}
\colorlet{teal}{softteal}
\colorlet{rust}{treered}
\colorlet{paper}{white}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=softteal,urlcolor=inkblue,
 pdfauthor={Eren Ercan},bookmarksnumbered=true,bookmarksdepth=2}
\allowdisplaybreaks[2]
\newcommand{\prf}[2]{\hyperref[#1]{#2}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\xx}{\boldsymbol{x}}
\newcommand{\ev}{\mathcal G}
\newcommand{\poly}{\mathcal P}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\C}{\mathbb C}

\newcommand{\HH}{\operatorname{Hess}}

\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Q}{\mathbb Q}
\hypersetup{pdftitle={Recovery from empirical moments at every fixed degree}}
\title{Recovery from empirical moments\\at every fixed degree}
\author{Eren Ercan}\date{}
\begin{document}
\maketitle
\begin{abstract}
For each fixed \(r\ge4\) and all sufficiently large \(d\), the moments through degree \(r\) of almost every real sample of size \(n\) determine its unordered rows precisely when \(nd<\binom{d+r}r-1\). The criterion holds with prescribed positive weights. We prove that replacing \(J\le c_r d\) rows loses at most \((r+1)J/(r-2)\) original rows when \((n+J)d<\binom{d+r}r-1\). Regular polygons attain the coefficient. When \(J\) is a multiple of \(r-2\), every equality case splits after cancellation into pairs of regular polygons under common affine maps. For a generic sum of \(m\) powers of degree \(r\) on \(\C^D\), a decomposition with \(e\le c_rD\) extra powers changes the total coefficient on at most \(2\lfloor e/(r-2)\rfloor\) original lines whenever \((m+e)D<\binom{D+r-1}r\). This is sharp. At or above the homogeneous count every original line can disappear for any \(e\ge1\). At subgeneric ranks \(m\ge2\) the shortest different nonredundant decomposition has length \(\min(m+r-2,\lceil\binom{D+r-1}r/D\rceil)\). For independent observations with densities, finite covariance and \(d=o(n)\), the edited moments retain the full-data minimax order for mean estimation at exponentially small failure probability in this recovery range.
\end{abstract}

\section{When do the moments determine the sample?}\label{sec:main}
Let \(\xx=(x_1,\ldots,x_n)\) be a list of points in \(\R^d\). Assign prescribed weights \(w_i\), and keep the monomial sums
\[
 S_w(\xx)=\left(\sum_{i=1}^n w_i x_i^\beta\right)_{1\le|\beta|\le r}.
\]
We assume these sums are unrounded. We identify lists up to permutation of the pairs \((w_i,x_i)\). Throughout, \(r\ge4\) is fixed and \(d\) is sufficiently large in terms of \(r\). Put
\[
 N_d=\binom{d+r}r-1,\qquad A_d=N_d/d,\qquad m_d=\lceil A_d\rceil-1 .
\]
For \(r=4\) the last size allowing recovery is the largest integer strictly below \((d^3+10d^2+35d+50)/24\).

\begin{thm}\label{th:main}
With positive weights, almost every real list is determined by \(S_w\) if and only if \(n<A_d\). Below this count the inverse on unordered lists is generically rational, also for prescribed nonzero complex weights. At equality almost every real list has either a positive even number of representations or a positive-dimensional family. Above equality a smooth real curve in the fibre can move every row of almost every list.
\end{thm}
A generic ordered list has coordinates algebraically independent over the field generated over \(\Q\) by the prescribed coefficients. The genericity requirement on two lists applies to each separately. A statement for general points holds on a nonempty Zariski open set. In particular, all exceptional sets here are null for any joint Lebesgue density.
\clearpage
\noindent\begin{minipage}{\linewidth}
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\pdfbookmark[1]{Contents}{front-contents}\tableofcontents
\endgroup
\end{minipage}
\begin{table}[H]
\pdfbookmark[1]{Table of results}{front-results}
\centering\small
\caption{Table of results. All dimension statements are for fixed \(r\ge4\) in sufficiently many variables. The last column links to proofs.}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Input or hypotheses & Conclusion & Proof\\
\midrule
Prescribed positive weights & Generic recovery precisely for \(nd<N_d\) &\prf{pf:main}{\ref*{th:main}}\\
At most \(J\le c_r d\) replacements & Loss at most \((r+1)J/(r-2)\) from one sample and sharp two-sample bounds &\prf{pf:edit}{\ref*{th:edit}}, \prf{pf:polygons}{\ref*{th:polygons}}\\
A longer Waring decomposition & Sharp persistence and disjoint lines &\prf{pf:waring}{\ref*{th:waring}}, \prf{pf:disjoint}{\ref*{th:disjoint}}\\
\(t\) prescribed lines to omit & Shortest length \(m+\min\{(r-2)\lceil t/2\rceil,R-m\}\) for a linear allowance &\prf{pf:profile}{\ref*{co:profile}}\\
Gradients at \(n<A_d\) general points & Full row rank and invertible Hessians at the marked points &\prf{pf:interp}{\ref*{th:interp}}\\
General polynomial of degree \(r\) & Full symmetric monodromy and general position of subsets of critical points &\prf{pf:mon}{\ref*{th:mon}}\\
Normal derivatives on a subspace & Independence and dimension estimate for several polynomials at once &\prf{pf:normal}{\ref*{le:normal}}\\
Subspace of the gradient kernel & Uniform expansion by simultaneous Hessians &\prf{pf:local}{\ref*{th:local}}\\
Arbitrary prescribed coefficients & Independent original vectors at every discrepancy &\prf{pf:weights}{\ref*{th:weights}}\\
Mean estimation with replacements & Full-data minimax order for independent observations and a finite i.i.d.\ comparison &\prf{pf:stat}{\ref*{th:stat}}, \prf{pf:thin}{\ref*{pr:thin}}\\
At \(n_d=\lceil A_d\rceil\) and beyond & Bounded defect, its geometric consequence and full column rank from \(n_d+1\) &\prf{pf:ceiling}{\ref*{th:ceil}}, \prf{pf:contact}{\ref*{pr:contact}}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{thm}\label{th:edit}
Let the weights be one. There is a constant \(c_r>0\) such that, for \(0\le J\le c_r d\) and \(n+J<A_d\), the following bounds hold. Write \(J=(r-2)b+u\), \(0\le u<r-2\).
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item After at most \(J\) replacements in a generic sample, every representation of the report by \(n\) rows loses at most
\[
 L=J+3b+\mathbf 1_{\{b>0,\ 2u\ge r-2\}}
\]
original points. Loss \(J+3b\) is possible whenever \(n\ge J+3b\).
\item Two generic originals giving the same report after at most \(J\) replacements each differ in at most \(B=2J+b\) points for \(r=4\), and at most \(B=2J\) points for \(r\ge5\). The maximum number of differences is \(\min(n,B)\). For \(r\ge6\), attaining \(2J\) requires the edited lists to coincide up to order.
\end{enumerate}
\end{thm}

\begin{figure}[H]\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=1cm]
\foreach \x/\angle/\titlee in {3.55/0/{Two insertions},11.55/36/{A disjoint alternative}}{
 \begin{scope}[shift={(\x,3.4)}]
 \node[font=\bfseries] at (0,2.93){\titlee};
 \draw[black!26,densely dotted] (0,0) circle (2.25);
 \draw[black!18] (-2.75,0)--(2.75,0) (0,-2.53)--(0,2.5);
 \foreach \a in {90,162,234,306,378}{
 \draw[black!32] ({\a+36}:2.25)--({\a+108}:2.25);
 }
 \begin{scope}[rotate=\angle]
 \foreach \a in {90,162,234,306,378}{
 \draw[softteal!65,dashed] (0,0)--(\a:2.25);
 \draw[inkblue,very thick] (\a:2.25)--({\a+72}:2.25);}
 \foreach \a in {162,234,378}{\fill[inkblue] (\a:2.25) circle (3.4pt);}
 \foreach \a in {90,306}{\draw[treered,line width=1.18pt,fill=white] (\a:2.25) circle (4.1pt);}
 \end{scope}
 \end{scope}
}
\draw[thick,->,softteal] (6.35,3.4)--(8.65,3.4) node[midway,above=4pt]{\(36^\circ\)};
\fill[inkblue] (.93,.42) circle (3.3pt);
\node[anchor=west] at (1.13,.42){Original};
\draw[treered,thick,fill=white] (4.1,.42) circle (4pt);
\node[anchor=west] at (4.31,.42){Inserted};
\node[anchor=west] at (7.03,.42){\(\displaystyle\sum_{j=0}^4 e^{2\pi i a j/5}=0,\quad 1\le |a|\le4\)};
\end{tikzpicture}
\caption{Five rows can disappear under two replacements at degree four. The restriction of any quartic to the circle uses only frequencies from \(-4\) to \(4\), so both pentagons give the same sums. Send the three filled vertices on the left to three general points by an affine map and use the same map on the right. On each side two more original rows are discarded.}\label{fig:poly}
\end{figure}

\begin{thm}\label{th:waring}
Let \(a_1,\ldots,a_m\in\C^D\) be generic, \(D\) sufficiently large, \(1\le e\le c_rD\), and
\[
 (m+e)D<\binom{D+r-1}r .
\]
In every expression of \(\sum_{i=1}^m a_i^r\) as at most \(m+e\) scalar multiples of \(r\)-th powers, at most \(2\lfloor e/(r-2)\rfloor\) original lines have changed total tensor, including missing lines. This is sharp when \(m\) is at least that bound. Even before collecting proportional terms at most \(e\) original tensors can be missing individually, and this is sharp for \(m\ge e\).
\end{thm}

Write \(R=\lceil\binom{D+r-1}r/D\rceil\). At and above \(R\) every original line can disappear with any positive allowance by Theorem~\ref{th:disjoint}. Corollary~\ref{co:profile} gives the shortest length when prescribed lines must disappear. For example, adding one term to a general sum of fourth powers below the shifted count preserves the total on every original line. Adding two terms permits the replacement of two fourth powers by four on their projective line. In both comparisons, fewer than \(r-2\) extra terms preserve every total.

\paragraph{Related results.}
Yang, Provost and Ahmed \cite{YPA} reconstruct observations
from selected marginal and joint moments, including samples with
repeated observations. We allow adversarial replacements.
The cubic comparison \cite{cubic} shares the Hessian expansion
argument. For $r\ge4$ the interpolation step uses stabilization. Alexander--Hirschowitz interpolation \cite[Theorem~1.1]{bo} gives the homogeneous gradient ranks used below. The partial interpolation theorem of Brambilla and Ottaviani \cite[Theorem~1.1]{partial} includes a value condition at each point. Here affine gradients alone are prescribed. The homogeneous identifiability theorem of Chiantini, Ottaviani and Vannieuwenhoven \cite[Theorem~1.1]{COV} concerns minimal decompositions. For longer ones, the splitting theorem of Lovitz and Petrov \cite[Theorem~4]{LP} gives sharp information once the original lines involved in a change are independent. We prove that independence when both lengths can have order \(D^{r-1}\). The crucial point in the affine proof is that a possible defect stops increasing along each residue class of the dimension. At stabilization a nonsingular Hessian forces the defect to vanish.

\section{Normal derivatives on a subspace}\label{sec:normal}
We treat affine polynomials modulo constants and homogeneous forms. For the latter in this section replace \(N_d\) by \(\binom{d+r-1}r\), defining \(A_d,m_d\) by the same quotient and rounding as before. Put \(g=r-1\). Take \(0\le e=o(d)\) and a positive multiple \(k=o(d)\) of \(r!\) with \(k\ge e\). Put \(p=d-k\). In both settings \(A_d\) is a polynomial in \(d\) with coefficients in \((1/r!)\mathbb Z\). Hence
\[
 \alpha=A_d-m_d=A_p-m_p\in[1/r!,1],\qquad
 M=m_p,\qquad R=m_d-e-M\sim\frac{kg}{g+1}\frac{p^{g-1}}{g!}.
\]
In variables \((u,v)\in\C^k\oplus\C^p\) choose \(R\) general ambient points and \(M\) general points on \(u=0\), independently.

Let \(W\) consist of polynomials of degree at most \(r\) vanishing on \(u=0\), taking only homogeneous ones in the second setting. For \(P\in W\) put \(f_P(v)=(\partial_{u_i}P(0,v))_{i\le k}\). Let \(E\subset W\) be the kernel of gradient evaluation at the ambient points and \(E_0\subset E\) the additional kernel of the evaluations of \(f_P\) at the \(M\) points. On \(W\) the gradients at \(u=0\) have only these \(k\) components.

\begin{lem}\label{le:ambient}
Let \(l\asymp k\) and \(a/l\le (1-\epsilon)p^{g-1}/g!\) with fixed \(\epsilon>0\). Homogeneous forms of degree \(r\) in \(l+p\) variables vanishing on the subspace of the last \(p\) variables prescribe arbitrary gradients at \(a\) general points.
\end{lem}
\begin{proof}
Distribute the points evenly among the \(l\) normal basis vectors \(e_i\), using those vectors as their first coordinates and general vectors \(v\) as their last coordinates. On the group \(u=e_i\), the term \(u_i T_i(v)\), with \(T_i\) homogeneous of degree \(g\), prescribes all tangential derivatives by Alexander--Hirschowitz interpolation, since \(g\ge3\) and \(p\) is large. Euler's identity then specifies its \(i\)-th normal derivative. First prescribe the discrepancy \(g\partial_{u_i}P-v^\top\nabla_v P\) with \(u_i^2 L_i(v)\), which contributes \((g+1)L_i(v)\). The forms \(L_i\) of degree \(g-1\) have enough independent evaluations on this group. Their terms vanish to first order on all other groups.

The remaining normal derivatives for coordinate \(i\) on other groups are simple values of \(T_i\). Its free space has dimension at least \((\epsilon+o(1))p^g/g!\), exceeding \(a=o(p^g)\). Simple evaluations of any space of polynomials are independent at general points up to its dimension, by choosing each point off the zero set of a remaining nonzero polynomial. Apply this after fixing the \(i\)-th group. The finitely many open requirements hold simultaneously.
\end{proof}
Consequently
\begin{equation}\label{eq:size}
 \dim E=N_d-N_p-Rd=kM+ed+\alpha k .
\end{equation}

\begin{lem}\label{le:normal}
For each fixed positive integer \(h\), for sufficiently large \(d\),
\[
 \dim E_0=ed+\alpha k .
\]
For any \(h\) linearly independent members of \(E_0\) the \(hk\) entries of their normal derivatives are independent polynomials. Over the field of the ambient positions the tuple of members has transcendence degree at least \(hkM\). A general single member of \(E_0\) is general in \(E\) over that field.
\end{lem}
\begin{proof}\phantomsection\label{pf:normal}
Write \(F\) for the field generated over \(\Q\) by the ambient positions.

\paragraph{A bound from the singular locus.}
Polynomials of degree at most \(g\) on \(\C^p\) whose zero set has singular locus of dimension at least \(p-c\) form a family of dimension at most
\[
 \binom{p+g}g-\binom{p-c+g}g .
\]
Take a generic member \(T\) of an irreducible stratum and a general point \(z\) of such a component of \(T=\nabla T=0\) over its coefficients. Differentiate \(T(z)=0\) along independent parameters of the stratum. Since \(\nabla T(z)=0\), every tangent polynomial vanishes at \(z\). Indeed the derivations extend to the coordinates of \(z\) by taking a transcendence basis and using separability. Thus the tangent polynomials vanish on the component. Some \(p-c\) coordinate functions there are algebraically independent, giving at least the displayed number of independent restrictions being subtracted. This applies to the constructible strata given by fibre dimension and includes the zero polynomial.

Take \(c=2hk=o(p)\). The bound is \(o(p^g)<M\). Every nonzero polynomial of degree at most \(g\) through the \(M\) general positions therefore has singular locus of dimension less than \(p-2hk\), since each position on a nonzero hypersurface costs one parameter. Any \(t\le hk\) independent such polynomials have common zero set of dimension at most \(p-t\). Where their gradients are independent this is immediate. The remaining points are singular for a nonzero combination whose projective coefficients cost at most \(t-1\) parameters.

The map \(P\mapsto f_P\) is injective on \(E\). If \(f_P=0\), each \(v\)-derivative contains at least two normal factors in every monomial and has degree at most \(g\). This space has dimension \(O_r(k^2p^{g-2})=o(R)\), so the evaluations force these derivatives to vanish. The derivatives in \(u\) now depend only on \(u\) and vanish identically as well, since \(k^g=o(R)\).

\paragraph{Counting simultaneous choices.}
Let \(t\) be the dimension of the span of the \(hk\) polynomials. By the zero-set estimate, given the tuple, each of the \(M\) points costs at most \(p-t\) parameters. Hence
\begin{equation}\label{eq:low}
 \trdeg_F(P_1,\ldots,P_h)\ge tM.
\end{equation}
We show that \(t<hk\) is impossible.

Regard the coefficients of the vector of polynomials as columns in \(\C^h\otimes\C^k\). Their span \(D\) has dimension \(t\). Specify it and a change of basis in \(\C^h\) at a cost \(O((hk)^2+h^2)=o(p^g)\). In the new order, after fixing the preceding polynomials, differences of choices of \(f_{P_i}\) take values in a fixed space of dimension \(j_i\) in \(\C^k\). This space is the projection onto coordinate \(i\) of the part of \(D\) with preceding coordinates zero. In particular \(\sum_i j_i=t\).

If \(t<hk\), the basis can be chosen to have some \(0<j_i<k\). Indeed if every such successive projection is zero or full in every basis, then \(D=B\otimes\C^k\) for some \(B\subset\C^h\). To see this, argue by induction on \(h\). The kernel of any first projection has the same property in the smaller space. If \(D\) contains some line tensored with \(\C^k\), split that summand off by choosing the first coordinate along the line and apply induction to the kernel. Otherwise every first projection has zero kernel by induction, so for \(D\ne0\) every nonzero coordinate functional induces an isomorphism \(D\to\C^k\). For \(h\ge2\) a pencil of two such maps has a singular member over \(\C\), a contradiction. This proves the assertion. A proper \(B\) would force a nonzero combination of the \(P_i\) to have zero \(f_P\).

It remains to count the choices at each step. A zero projection costs nothing by injectivity, and a full one costs at most \(kM+ed+\alpha k\). For \(0<j=j_i<k\) we show that the cost is at most
\begin{equation}\label{eq:saving}
 jM-\gamma_r p^g .
\end{equation}
Here \(\gamma_r>0\) depends only on \(r\). Work on differences of choices, which are members of \(E\) with \(f_P\) in the prescribed \(j\)-space. Set \(\theta=1/(4r)\).

\paragraph{When \(j\le (1-\theta)k\).}
Make a change of normal coordinates so that \(f_P\) uses only the first \(j\) entries, with variables \(u'\), and denote the rest by \(u''\). Even if this change depends on the positions, at least \(R-O(k^2)\) transformed ambient points are jointly general over its entries. Indeed the array has transcendence degree at least \(Rd-O(k^2)\) over the change. Delete every row containing any coordinate outside a transcendence basis chosen from the array.

Specify all coefficients involving \(u'\) except \(\sum_{i\le j}u'_iT_i(v)\) with homogeneous \(T_i\) of degree \(g\). This costs \(O_r(jkp^{g-1})=o(jp^g)\). In the remaining tangential equations the unknown terms have the form
\[
 \sum_{i\le j}u'_i\nabla T_i(v)+L(u'',v),
\]
where each component of \(L\) has degree at most \(g\) and at least two normal factors. Enlarge to arbitrary such components. Use \(O_r(k^2p^{g-2})=o(R)\) rows to eliminate their coefficients. For a rank lower bound specialize just these rows to \(u'=0\) with general \((u'',v)\) giving invertible evaluation. On the remaining rows set \(u'\) to basis vectors. Alexander--Hirschowitz interpolation gives rank at least
\[
 p\min\left\{R-o(R),\ j\left\lfloor\binom{p+g-1}g/p\right\rfloor\right\}
\]
on the \(T_i\) after elimination. The specialization proves this on general rows by a minor including the full evaluation block for \(L\). Divided by \(jp^g/g!\), the bound exceeds \(g/(g+1)\) by a fixed positive margin since \(k/j\ge1/(1-\theta)\). Subtracting from \(j\binom{p+g-1}g\) and including the specified coefficients proves \eqref{eq:saving}, as \(M\sim p^g/(g+1)!\) and \(f_P\) determines \(P\).

\paragraph{When \(a=k-j<\theta k\).}
Prescribing the \(a\) omitted entries of \(f_P\) has rank at least
\[
 a\binom{p+g-1}g-o(ap^g)
\]
on \(E\). Indeed put the omitted directions first by a change specified by \(O(ak)\) parameters, completing a basis with coordinate vectors. Start with \(\sum_{i\le a}u_iT_i(v)\) and impose zero on the first \(a\) derivatives at all ambient points, at cost at most \(aR=o(ap^g)\). On the \(R-O(ak)\) jointly general rows, correct the other derivatives by forms using just the last \(j\) normal variables and \(v\) and vanishing when those normal variables vanish. Lemma~\ref{le:ambient} applies because \(g/((g+1)(1-\theta))<1\). Impose the remaining derivatives at cost \(O(akd)=o(ap^g)\). The omitted entries are unchanged. Subtraction from \eqref{eq:size} proves \eqref{eq:saving}.

The total excess from full steps is at most \(h(ed+\alpha k)=o(p^g)\). Thus one partial step would contradict \eqref{eq:low}. This proves \(t=hk\). Finally \(\dim E_0\ge ed+\alpha k>0\). Apply the result for \(h=1\) to a general member of \(E_0\) over all positions. Its joint transcendence degree with the \(M\) positions over \(F\) is \(Mp+\dim E_0\), and at most \(\dim E+M(p-k)\). Equality follows, and the member itself has transcendence degree \(\dim E\) over \(F\).
\end{proof}

\section{Why the last subcritical gradients are independent}\label{sec:interp}
We use the Hessian at a marked ambient point. In fact we can keep the relevant entries at many marked points free at once.

\begin{lem}\label{le:jets}
Mark \(s\le k/(4r)\) of the ambient points. After a change of normal basis and a shear adding linear functions of \(u\) to \(v\), these points are \((e_i,0)\), \(1\le i\le s\). On \(E\) the \(v,v\) and \(u,v\) blocks of all their Hessians are jointly arbitrary. In the homogeneous case omit the radial direction \(u_i\) at point \(i\). In the affine case one can also obtain a nonsingular Hessian at the first point.
\end{lem}
\begin{proof}
The changes preserve \(u=0\) and leave the unmarked ambient points general over the marked ones. For the two blocks use terms
\[
 u_i^{r-2}T_i(v),\qquad
 u_i^{r-2}u_j L_{ij}(v)\quad(j\ne i),\qquad
 u_i^{r-2}(u_i-1)L_{ii}(v)
\]
with homogeneous quadrics \(T_i\) and linear forms \(L_{ij}\), omitting the last term for forms. They are critical at all marks, and their indicated second derivatives there are independent because \(r-2\ge2\). In the affine case for a nonsingular first Hessian one can start with
\[
 u_1^{r-2}\left(\sum_j v_j^2+\sum_{i>1}u_i^2\right)+u_1^2(u_1-1)^2 .
\]
This is critical at all marks and has nonzero diagonal Hessian entries at the first, with zero off-diagonal entries.

Correct the first \(s\) normal derivatives at all unmarked points by terms \(u_i G_i(v)\) with \(G_i\) homogeneous of degree \(g\), using \(R=o(p^g)\). These vanish through order two at all marks. Correct every other derivative by homogeneous forms in the last \(k-s\) normal variables and \(v\) vanishing on the tangential subspace. Lemma~\ref{le:ambient} applies by the same strict margin used in Lemma~\ref{le:normal}. These forms also vanish through order two at the marks.
\end{proof}

\begin{thm}\label{th:interp}
Let \(\poly_d\) be the affine polynomials of degree at most \(r\) modulo constants. For \(n<A_d\), the gradient map
\[
 \ev_{\xx}\colon\poly_d\longrightarrow(\C^d)^n,\qquad
 P\longmapsto(\nabla P(x_i))_{i\le n}
\]
is onto on a general list. A general member of its kernel \(K_{\xx}\) has invertible Hessian at all \(n\) points.
\end{thm}
\begin{proof}\phantomsection\label{pf:interp}
Take \(e=0\), \(k=r!\) and \(n=m_d\). Let \(b_d\) be the difference between \(dm_d\) and the generic rank. At the specialization of Section~\ref{sec:normal}, first use polynomials in \(v\) to attain rank \(pM-b_p\) on the tangential gradients on the subspace. On \(W\) the remaining \(Rd+kM\) equations are independent by Lemma~\ref{le:normal}. The rank at the specialization is therefore \(dm_d-b_p\). It follows that
\[
 0\le b_d\le b_{d-k}.
\]
In each of the finitely many residue classes this integer stabilizes. From that point on the specialization has the generic rank, whatever the initial defect was.

At the first ambient point the kernel on this specialization contains a member with invertible Hessian by Lemmas~\ref{le:jets} and~\ref{le:normal}. In the latter lemma generality in \(E\) is essential, since this member must belong to \(E_0\). As rank is maximal at the specialization, the kernels form a vector bundle in a neighbourhood. Thus a general member on a general list has nonsingular Hessian there, and by symmetry at every point simultaneously.

If the defect were positive, at a generic list there would be a nonzero relation \(\sum_i b_i^\top\nabla P(x_i)=0\) valid on \(\poly_d\), with coefficients rational in all the coordinates. Differentiate this identity first, then evaluate on a member of \(K_{\xx}\). The derivatives of \(b_i\) disappear and we get
\[
 \sum_i b_i^\top\HH P(x_i)\,\mathrm dx_i=0 .
\]
The variations are independent. Invertibility forces every \(b_i=0\). Thus the stabilized defect is zero. Deleting points proves the assertion for the entire range.
\end{proof}

\section{From critical points to recovery}\label{sec:contact}
A general \(P\in\poly_d\) has \(g^d\) distinct critical points in affine space. Indeed the homogenized gradient equations have no common point at infinity and the affine Jacobians are nonsingular for \(P=\sum_j(X_j^r/r-X_j)\). Both requirements are open by projective elimination, and B\'ezout's theorem gives the count. Over this open set the ordered choices of distinct critical points form finite unramified covers.

\begin{thm}\label{th:mon}
Analytic continuation gives the full symmetric group on the \(g^d\) critical points. For \(n<A_d\), every ordered choice of \(n\) critical points of a general \(P\) satisfies any specified dense open condition on lists. If \(N_d-nd\ge2\), two general members of \(K_{\xx}\) on a general list have common critical scheme precisely the reduced list.
\end{thm}
\begin{proof}\phantomsection\label{pf:mon}
Consider triples \((x,y,P)\) with \(x\ne y\) and both gradients zero. For fixed \(x,y\) these are \(2d\) independent linear conditions. Even a quadratic can prescribe the gradients, since a symmetric bilinear form can have arbitrary first row in a basis starting with \(x-y\). The incidence is therefore a vector bundle on the irreducible open set of distinct pairs. Its restriction over the open set of simple critical points is connected. Thus the action is doubly transitive.

To obtain one transposition choose \(F'\) monic of degree \(g\) with a double zero at zero and otherwise simple nonzero roots. Take
\[
 P=F(X_1)-tX_1+\sum_{j=2}^d\left(\frac{X_j^r}{r}-X_j\right)
       +\epsilon X_1\sum_{j=2}^d c_j(X_j-1).
\]
There are no roots at infinity. Near \(\epsilon=t=0\), each choice \(\eta_j^g=1\) gives a local solution of the last \(d-1\) equations with \(X_j=\eta_j(1-\epsilon c_j X_1)^{1/g}\). The remaining equation is
\[
 t=F'(X_1)+\epsilon\sum_{j=2}^d c_j\big(\eta_j(1-\epsilon c_j X_1)^{1/g}-1\big).
\]
At \(\epsilon=0\) each branch has a nondegenerate critical point at zero. For small \(\epsilon\) these persist, with critical values
\(\epsilon\sum_{j\ge2} c_j(\eta_j-1)+O(\epsilon^2)\), pairwise distinct for general \(c_j\) and small nonzero \(\epsilon\). Each neighbourhood contains two solutions with multiplicity, and the simple roots away from zero persist, accounting for all \(g^d\). A loop around just one critical value exchanges its two roots by the local square-root coordinate at the fold. Double transitivity now gives every transposition.

On the open set where \(\ev_{\xx}\) has rank \(nd\), the pairs \((\xx,P)\) with \(P\in K_{\xx}\) form a vector bundle of total dimension \(N_d\). Theorem~\ref{th:interp} gives a point where the differential of projection to \(P\) has zero kernel. Indeed fixing \(P\) gives the equations
\[
 \HH P(x_i)\dot x_i=0,\qquad 1\le i\le n .
\]
Hence this projection is dominant. By transitivity the full cover over the simple locus is irreducible, since the group acts transitively on the ordered choices. Its open part in the bundle projects dominantly to the lists. For a given proper closed exceptional set of lists, its inverse image in the cover has smaller dimension, as does its projection to the polynomial coefficients. This proves the first assertion.

Mark \(n\) critical points of a general \(P\). If there is an unmarked point critical for all of \(K_{\xx}\) at the generic pair, every unmarked point has that property. Indeed the subgroup fixing the marked points permutes the others transitively, and the condition is algebraic, given by the rank of the gradient matrix with one more point. Equivalently one may apply irreducibility to the cover with one extra mark.

For general \(P\), any \(Q\in\poly_d\) critical on the full set of roots of \(\nabla P\) is a scalar multiple of \(P\). First, the polynomials of degree at most \(g\) vanishing on those roots are spanned by the \(d\) partial derivatives of \(P\). To see the dimension bound, at the product-grid example the monomials of degree at most \(g\) with every exponent below \(g\) are linearly independent on the grid by orthogonality. This leaves dimension \(d\), and the rank persists on an open set. The partial derivatives themselves are independent there. Thus
\(\nabla Q=A\nabla P\) for a constant matrix \(A\). The requirement that \(A\HH P\) be symmetric identically admits only scalar \(A\) for general \(P\). This is another open rank condition. Take a diagonal leading part \(\sum_j X_j^r\) and a quadratic part with every off-diagonal entry nonzero. The pure powers of degree \(r-2\) in the Hessian force \(A\) to be diagonal, and the constant part forces its diagonal entries to agree.

Consequently \(\dim K_{\xx}\ge2\) excludes every extra common root. For a general \(P\in K_{\xx}\) the roots are simple, so any subscheme cut from them is reduced. A second general member avoids each unwanted root because each imposes a proper linear condition. These conclusions descend to general lists since the pair incidence dominates them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} below the count]\phantomsection\label{pf:main}
First, for a general polynomial there is no nontrivial relation \(\sum c_i z_i=0\) among its \(g^d\) distinct critical points \(z_i\) from any prescribed finite list of nonzero coefficient vectors. Indeed a relation holding identically for an ordering on an open set would continue along all loops. Applying a transposition and subtracting gives \((c_i-c_j)(z_i-z_j)=0\) for each pair. Thus all \(c_i\) agree. The sum of all roots is generically nonzero, as one sees by translating the product-grid example and dropping the constant term. For each fixed coefficient vector the exceptional locus is closed on the simple locus by finiteness of the ordered cover, and proper by the argument just given.

Take \(\xx\) generic over the field generated by the prescribed weights. For a competing list of length \(l\le n\) with prescribed nonzero weights \(v\), extend each derivation in the \(nd\) free coordinates of \(\xx\) to a field containing that list. One can kill a transcendence basis of the extension and then extend uniquely across the remaining algebraic extension by separability. Differentiating \(S_v(\boldsymbol y)=S_w(\xx)\) gives
\[
 \operatorname{im}\mathrm d S_w(\xx)\subseteq\operatorname{im}\mathrm d S_v(\boldsymbol y).
\]
The left side has dimension \(nd\) by Theorem~\ref{th:interp}. Hence \(l=n\) and the two tangent images agree. In particular both lists have distinct points, since a repetition makes two derivative blocks proportional. By pairing monomial sums with polynomial coefficients both lists consist of critical points of every \(P\in K_{\xx}\).

Choose a general member of this kernel. By the dominance proved in Theorem~\ref{th:mon} it avoids the finitely many exceptional relations obtained by distributing the two prescribed weight vectors among its roots and subtracting. Equality of first moments now forces the same aggregate weight at every root. This proves the assertion for a generic list. The existence of an inequivalent competitor is a constructible condition by projection, so its closure is proper. Countably many such exceptional sets have measure zero.

This works for each prescribed competing weight vector, without assuming equality of the sums of weights. The quotient by permutations within equal-weight classes is generically one-to-one over the image. Its function field extension has degree one because the generic extension is finite and separable in characteristic zero. This proves birationality.
For a Borel inverse on real samples restrict to a permutation-invariant open set of uniqueness and sort lexicographically. The injective Borel map on this set has a Borel inverse on its image by the Lusin--Souslin theorem. In particular, for equal weights every symmetric Borel decision is preserved almost surely under any joint density, and the sums generate the field of multisymmetric rational functions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main} at and above the count]
If the generic differential rank is below \(nd\), a general real list with positive weights lies on a smooth positive-dimensional fibre by the constant rank theorem. This includes every \(n>A_d\). The dimension of the tangent kernel projected to a row is the same for every row at a general list, by permutation symmetry of the ranks after nonzero column scalings. It is therefore positive. A tangent vector outside the finitely many proper subspaces fixing some row gives the claimed motion.

It remains to handle full rank when \(n=A_d\). Write \(F=S_w\), \(N=nd=N_d\). The map is proper since the trace of the second moment is \(\sum_i w_i\|x_i\|^2\). Almost every input gives a regular value. Indeed critical values are null by Sard's theorem, and over the full-rank open set a countable cover by local inverses shows that the preimage of a null set there is null. The remaining inputs belong to the zero set of a nonzero maximal minor by the full rank assumption in this case.

Fix an attained regular value \(y\). Its fibre is compact and discrete, hence finite. All lists there have distinct rows by the proportionality of derivative blocks at a repetition. Away from the fibre put
\[
 \Phi(\xx)=\frac{F(\xx)-y}{\|F(\xx)-y\|}\in\mathbb S^{N-1}.
\]
Choose a regular value \(v\) of \(\Phi\) with negative second-moment trace and outside the images of all lists with a repeated row. Sard's theorem allows this since each repeated-row subspace has dimension \(N-d<N-1\).

The inverse image of the ray \(y+[0,\infty)v\) is closed and bounded by the trace condition. It is a smooth one-manifold away from the initial fibre by regularity of \(v\), and a half-interval near every point of the fibre by local invertibility. The permutations preserving the weights act freely on the whole manifold. Its quotient is a compact one-manifold with boundary, by choosing local charts disjoint from their distinct translates. The boundary points correspond precisely to the representations of \(y\) modulo these permutations. Their number is even by the boundary count for compact one-manifolds \cite[\S4]{milnor}.
\end{proof}

\section{Tangent relations for longer lists}\label{sec:mechanism}
Write \(a_i=(1,x_i)\) for affine lifts. Products such as \(a_i^{r-1}f_i\) are symmetric products. In the affine setting we fix all coefficients, which may have either sign. In the homogeneous setting arbitrary coefficients can be absorbed into the vectors.

\begin{thm}\label{th:weights}
Take prescribed nonzero complex coefficients on both sides of
\[
 \sum_{i=1}^m w_i a_i^r=\sum_{j=1}^{m+e} c_j y_j^r
\]
with affine lifts on both sides and generic original points. If \(m+e<A_d\) and \(1\le e\le c_r d\) for a sufficiently small \(c_r>0\), the original lifts at which the total coefficient has changed are independent. There are at most \(2\lfloor e/(r-2)\rfloor\) of them.
\end{thm}

It suffices to work along every sequence \(1\le e=o(d)\). Otherwise there are counterexamples in arbitrarily large dimensions with \(e/d\le1/i\) for every positive integer \(i\). Choose one in each of successively increasing dimensions.

The derivative of each summand has image \(a_i^{r-1}H\), where \(H\) is the space of permitted velocities. A competing list has at most \(ed\) additional derivative directions. A second differentiation places the images of a space of relations under \emph{all} the corresponding Hessians in one small space. To contradict this inclusion we need the uniform estimate of Theorem~\ref{th:local}. Figure~\ref{fig:pivots} shows how to add contributions of successive projections. A separate argument is needed when two disjoint sets of rows both retain almost the entire space of relations.
\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=1cm]
\node at (3.38,5.4) {Relations \(f\) on the retained rows};
\node at (11.48,5.4) {Images under simultaneous Hessians};
\foreach \shift/\width/\unit in {0/5.6/1,8.1/5.6/1}{
\begin{scope}[shift={(\shift,0)}]
\foreach \ya/\yb/\name in {3.6/4.8/{I_1},2.1/3.6/{I_2},.9/2.1/{I_3}}{
\draw[black!50] (.6,\ya) rectangle (6.2,\yb);
\node at (.22,{(\ya+\yb)/2}) {\(\name\)};}
\end{scope}}
\foreach \x/\y/\u/\v/\lab/\col in
{.6/3.6/1.45/4.8/{r_1}/inkblue,1.45/2.1/2.7/3.6/{r_2}/softteal,2.7/.9/3.4/2.1/{r_3}/treered,
8.7/3.6/10.4/4.8/{>2r_1}/inkblue,10.4/2.1/12.9/3.6/{>2r_2}/softteal,12.9/.9/14.3/2.1/{>2r_3}/treered}{
\fill[\col!17] (\x,\y) rectangle (\u,\v);
\draw[thick,\col] (\x,\y) rectangle (\u,\v);
\node at ({(\x+\u)/2},{(\y+\v)/2}) {\(\lab\)};
\ifdim\y cm>1cm\fill[\col!7] (\x,.9) rectangle (\u,\y);
\draw[\col!65,dashed] (\x,.9)--(\x,\y) (\u,.9)--(\u,\y);\fi}
\foreach \x/\y in {2.05/4.2,3.05/4.2,3.05/2.85,11.65/4.2,13.6/4.2,13.6/2.85}
\node[black!60] at (\x,\y) {\(0\)};
\draw[dotted,thick,black!65] (3.4,4.8)--(3.4,.9);
\node at (4.8,2.85) {\(\dim F\)};
\draw[->,thick] (4.32,2.5)--(3.45,2.5);
\draw[->,thick] (6.4,2.85)--node[above]{\(\HH P\)}(7.8,2.85);
\node at (3.38,.44) {\(r_1+r_2+r_3\)};
\node at (11.48,.44) {\(>2(r_1+r_2+r_3)\)};
\end{tikzpicture}
\caption{Column spaces on three successive groups of rows. After projecting to \(I_1\), keep the kernel for the next step. The zeros above each pivot block persist because the Hessians act separately on rows. Thus the dimensions gained on successive groups add, even when different groups require different polynomials. Widths illustrate dimensions schematically.}\label{fig:pivots}
\end{figure}

\section{Expansion on two disjoint sets of rows}\label{sec:separated}
The next argument concerns ordinary symmetric matrices. It provides a fixed number of matrices per row, independent of the number of rows. We need this uniformity since Lemma~\ref{le:normal} allows the number of normal directions to grow as \(o(d)\) when the number of polynomials stays fixed.

\begin{lem}\label{le:quantum}
There is an absolute odd integer \(h\ge 1000\) with the following property. On \(L=\bigoplus_{i=1}^s\C^N\), for \(N\) large and \(s\le N^2\), there are \(h\) block diagonal matrices \(Z_a\) with symmetric unitary blocks, including the identity, such that for every \(t\)-space \(F\subset L\) and partition of the rows into two sets with projection ranks \(t_1,t_2\),
\begin{equation}\label{eq:quantum}
 \dim\sum_{a=1}^h Z_a F\ \ge\ t+(t_1+t_2-t)/16 .
\end{equation}
\end{lem}

\begin{proof}\phantomsection\label{pf:quantum}
By Pisier's theorem on separated quantum expanders \cite[Definition~1.1 and Theorem~1.3]{pisier}, with both parameters \(1/2\), we can choose a fixed, sufficiently large integer \(n_0\) and \(s\) tuples \((U_{ia})_{a\le n_0}\) of \(N\) by \(N\) unitary matrices. Their number can be exponential in \(N^2\). On the matrices with Hilbert--Schmidt norm, the map
\[
 X\longmapsto n_0^{-1}\sum_a U_{ia}XU_{ja}^*
\]
has norm at most \(1/2\) for \(i\ne j\), and has this bound on traceless matrices for \(i=j\). Thus with \(U_a=\bigoplus_i U_{ia}\), the average conjugation fixes the block scalars and contracts their orthogonal complement by a factor at most \(1/2\).

Write each \(U_{ia}\) as a product of two symmetric unitaries. A unitary diagonalization \(W\Lambda W^*\) gives the factors \(W\Lambda W^\top,\overline W W^*\). Use the two block diagonal factors of each \(U_a\) and the identity as our \(h=2n_0+1\) matrices. Let \(P\) be the orthogonal projection onto \(F\), with \(w_i=\tr P_{ii}\). The squared Hilbert--Schmidt norm of its component among the block scalars is \(\sum_i w_i^2/N\). Consequently
\[
 \frac1{n_0}\sum_a\|(1-P)U_aP\|_{\rm HS}^2
 =t-\frac1{n_0}\sum_a\tr(PU_aPU_a^*)\ \ge\
 \tfrac12\left(t-\sum_i w_i^2/N\right).
\]
If \(\dim\sum Z_a F=t+r\), then \((1-P)Z_aP\) has rank at most \(r\) and operator norm at most one. Inserting \(P+(1-P)\) between the two factors of each \(U_a\) bounds the left side by \(4r\).

The row traces can be adjusted without changing \(r\), as in Figure~\ref{fig:balance}. In a matrix whose columns form a basis of \(F\), choose a nonzero maximal minor using \(t_1\) coordinates in the first set, and another using \(t_2\) in the second. Such choices follow by extending independent rows. Let \(u,v\in[0,N]^s\) count the coordinates used in each block by these minors. Multiplying each block by a positive scalar commutes with all \(Z_a\). We can make the trace vector \(w\) arbitrarily close to \(w_*=(u+v)/2\) by such scalings.

Indeed scale block \(i\) by \(e^{x_i/2}\) and write \(C(x)\) for the resulting basis matrix. Then \(w\) is the gradient of
\[
 \log\det(C(x)^*C(x))=\log\sum_z c_z e^{\langle z,x\rangle},
\]
by the projection formula \(P=C(C^*C)^{-1}C^*\). Here the \(c_z>0\) are sums of squared moduli of minors grouped by their counts, by Cauchy--Binet. Subtract \(\langle w_*,x\rangle\) from this logarithm. The resulting function is bounded below by the two chosen terms. Add \(\eta\|x\|^2\) and minimize. At the minimizer \(\eta\|x\|^2=O(1)\) by comparison with zero, so \(w-w_*=-2\eta x\to0\) as \(\eta\downarrow0\).

For \(y=(u_i+v_i)/2\), one has \(y(1-y/N)\ge |u_i-v_i|/4\). The two groups give \(\sum_i|u_i-v_i|\ge 2(t_1+t_2-t)\). Taking limits in the bound for \(4r\) proves \eqref{eq:quantum}.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\foreach \o/\a/\t/\l in {0/0.25/{(x,x/4)}/{(16N/17,N/17)},8.11/1/{(x,x)}/{(N/2,N/2)}}{
  \begin{scope}[shift={(\o,0)}]
    \node at (3.56,4.63){\(F=\{\t:x\in\C^N\}\)};
    \draw[->,black!48] (.55,.79)--(3.70,.79) node[right,black] {\(H_1\)};
    \draw[->,black!48] (.55,.79)--(.55,4.04) node[above,black] {\(H_2\)};
    \draw[black!32,densely dotted] (.55,.79) ++(2.68,0) arc (0:90:2.68);
    \draw[inkblue,line width=1.2pt,->] (.55,.79)--++(2.8,{2.8*\a});
    \pgfmathsetmacro\xx{.55+2.68/sqrt(1+\a*\a)}
    \pgfmathsetmacro\yy{.79+2.68*\a/sqrt(1+\a*\a)}
    \draw[softteal,dashed] (.55,\yy)--(\xx,\yy)--(\xx,.79);
    \fill[inkblue] (\xx,\yy) circle (2.55pt);
    \foreach \u/\v/\c/\lab in {4.88/{1/(1+\a*\a)}/inkblue/1,5.93/{\a*\a/(1+\a*\a)}/softteal/2}{
      \draw[black!35] (\u,.79) rectangle ++(.68,2.68);
      \fill[\c!72] (\u,.79) rectangle ++(.68,{2.68*\v});
      \node at ({\u+.34},.48) {\(w_{\lab}\)};
    }
    \node at (4.83,3.79){\(N\)};
    \node at (3.56,-.20){\((w_1,w_2)=\l\)};
  \end{scope}
}
\draw[thick,->,treered] (7.07,2.25)--(8.38,2.25);
\node[treered] at (7.71,2.61){\(\times 4\)};
\end{tikzpicture}
\caption{Both projections have rank \(N\), yet the first subspace is close to one summand. Rescaling its second coordinate by four preserves every block diagonal image rank. The bars give the traces of the diagonal blocks of the orthogonal projection. After balancing, \(N-(w_1^2+w_2^2)/N=N/2\), forcing at least \(N/16\) new dimensions in Lemma~\ref{le:quantum}.}\label{fig:balance}
\end{figure}

\subsection{Projection of a family of symmetric matrices}
We will have Hessian blocks lying in a family of small codimension. We need to vary a large principal submatrix in each block simultaneously.

\begin{lem}\label{le:compress}
Let \(X\) be an irreducible complex algebraic variety in a product of spaces of symmetric bilinear forms on vector spaces \(V_i\). At a smooth point of \(X\), suppose the projection of its conormal space to each \(\Sym^2 V_i\) has dimension at most \(c\). There are subspaces \(W_i\subset V_i\) of codimension at most \(2\lceil\sqrt c\rceil\) for which the restrictions of the forms in \(X\) are Zariski dense in the full product of spaces of symmetric forms on the \(W_i\).
\end{lem}
\begin{proof}
For \(B\subset\Sym^2 V\) of dimension at most \(c\), we find \(W\) of the stated codimension with \(B\cap\Sym^2 W=0\). Regard tensors as symmetric maps \(V^*\to V\). Intersect \(B\) successively with the equations \(T\lambda=0\), choosing \(\lambda\) of maximal evaluation rank on the current space. As long as this rank is at least \(\lceil\sqrt c\rceil\), at most \(\lceil\sqrt c\rceil\) such moves suffice. Stop when the space is zero or the maximal rank is smaller.

In the latter case let the current space be \(B'\), choose a maximizing \(\lambda\), and set \(U=B'\lambda\). For \(T\in B'\) killing \(\lambda\), every \(T\mu\) lies in \(U\). Indeed the evaluation maps at \(\lambda+z\mu\) have constant rank near zero. Extend \(T\) locally to a differentiable family in their kernels by solving with a fixed invertible minor. Differentiation gives \(T\mu=-T'(0)\lambda\). Hence after this one step every remaining tensor lies in \(\Sym^2 U\), and \(\dim U\) more evaluations suffice. The common kernel in \(V\) of the chosen functionals gives \(W\).

Apply this to each projected conormal. The conormal meets the direct sum of the \(\Sym^2 W_i\) trivially, so the differential of restriction on \(X\) is onto. This proves density.
\end{proof}

\section{Uniform estimates for simultaneous Hessians}\label{sec:local}
Use the notation of Section~\ref{sec:normal} for the two settings. In the affine case \(H_i=\C^d\). For homogeneous forms take \(H_i=\C^d/\C a_i\). At a singular point the Hessian kills \(a_i\) by Euler's identity and so defines a symmetric form on the quotient. Use local bases on these spaces and denote their common coordinate space by \(H\), identifying the output dual by coordinates. Put \(K_A=\ker\ev_A\) for the appropriate gradient map, and \(x_i=a_i\) for homogeneous forms.
For a set of indices \(I\) and a vector space \(Q\) of polynomials write
\[
 \mathcal H_I(Q)F
   =\spn\{(\HH P(x_i)f_i)_{i\in I}: P\in Q,\ f\in F\}
   \subseteq H^I,\qquad F\subseteq H^I .
\]
Fix \(h\) from Lemma~\ref{le:quantum} and take
\[
 b=1000e,\quad B=bd,\quad R_0=1000e,\quad s=4000b,\quad
 k=r!hs,\quad q=\lfloor d/1000\rfloor .
\]
The constants simplify the comparisons.

\begin{thm}\label{th:local}
For \(e\ge1,\ e=o(d)\), let \(A\) be a general list of \(m_d-e\) points. For sufficiently large \(d\) the following hold simultaneously for every \(Q\subset K_A\) of codimension at most \(ed\), on any set \(I\) of at most \(s\) rows. Write \(t=\dim F\).
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item If \(R_0\le t\le q\), then \(\dim\mathcal H_I(Q)F>2t\).
\item If \(t\le B\), then \(\dim\mathcal H_I(Q)F>t-B/1000\).
\item If \(t\le B\) and \(I\) splits into two sets on each of which the projection of \(F\) has rank at least \(0.98B\), then \(\dim\mathcal H_I(Q)F>B\).
\end{enumerate}
\end{thm}

\begin{proof}[Proof of Theorem~\ref{th:local}]\phantomsection\label{pf:local}
Put the chosen rows among the \(R\) ambient points of Section~\ref{sec:normal}, padding with zero components to \(s\) rows. At this specialization the full gradient matrix has maximal row rank. Indeed we first prescribe tangential gradients on the subspace by Theorem~\ref{th:interp} or Alexander--Hirschowitz in dimension \(p\). Lemma~\ref{le:normal} and \eqref{eq:size} give all other derivatives independently on \(W\). Use the coordinates of Lemma~\ref{le:jets}, with \(V=\C^p\) denoting the tangential coordinate space. On this specialization \(Q\cap E_0\) has dimension at least \(\alpha k\ge h\). Choose \(h\) independent members \(P_a\) there. By Lemma~\ref{le:normal}, over the field of ambient positions this tuple costs at least
\begin{equation}\label{eq:budget}
 hkM=h\dim E-h(ed+\alpha k)
\end{equation}
parameters. In particular it loses only \(o(d^2)\) from the full space \(E^h\).

\paragraph{Small projections.}
Suppose (i) fails. Write \(F\) as the image of an injection \(C:T\to H^s\) from a \(t\)-space \(T\), with blocks \(C_i\). The map
\[
 (f_a)_{a\le h}\longmapsto
 \left(\sum_a\HH P_a(x_i)C_i f_a\right)_{i\le s}
\]
on \(\C^h\otimes T\) has kernel \(U\) of codimension at most \(2t\). We first restrict \(T\) so that the equations from \(U\) use many of the directions in each individual block.

For \(A'\subset T^*\) a subspace, let \(\rho(A')\) be the dimension of the image of \((\C^h)^*\otimes A'\) in \(U^*\). Minimize \(\rho(A')-h\dim A'/2\), and denote a minimizer by \(A_0\). Since the value at zero is zero and \(\rho(A_0)\ge h\dim A_0-2t\), we have \(\dim A_0\le4t/h\). Replace \(T\) by \(T'=A_0^\perp\), \(U\) by \(U'=U\cap(\C^h\otimes T')\), and \(C_i\) by its restriction. The projected image of \(U'\) under \(1\otimes C_i\) has dimension at least \(h\ell_i/2\), where \(\ell_i=\rank(C_i|_{T'})\). Indeed its dimension is
\[
 \rho(A_0+\im C_i^*)-\rho(A_0)
 \ \ge\ (h/2)\dim((A_0+\im C_i^*)/A_0)
\]
using the original \(C_i\) in this display. This follows by duality since the forms on \(U\) vanishing on \(U'\) are precisely the image of \((\C^h)^*\otimes A_0\).

Choose a basis of \(T'\). Specifying the restricted matrices and \(U'\) now costs at most
\[
 (d+t)\sum_i\ell_i+2ht^2,\qquad \sum_i\ell_i\ge(1-4/h)t .
\]
The second cost uses codimension at most \(2t\) for \(U'\). We claim that, for these fixed choices, the equations on \(E^h\) have rank at least
\begin{equation}\label{eq:many}
 (hd/10)\sum_i\ell_i .
\end{equation}
Retain just the \(V\)-coordinates of the outputs. Project the subspace \((1\otimes C_i)U'\) to the \(h\) tangential inputs and to the \(h\) normal inputs separately, with respective ranks \(a_i,c_i\). Thus \(a_i+c_i\ge h\ell_i/2\).

By Lemma~\ref{le:jets}, the tangential rows of the Hessian blocks are free subject only to symmetry of each \(V\times V\) block. The tangential inputs lie in \(h\) copies of a subspace \(V_i\subset V\) of dimension at most \(\ell_i\le q\), the tangential projection of \(\im C_i\). The blocks from \(V_i\) to the dual of a complement are free, giving at least \((p-q)\sum_i a_i\) equations. The mixed blocks alone give \(p\sum_i c_i\) equations. The larger bound gives \eqref{eq:many}.

This violates \eqref{eq:budget} since
\[
 (hd/10)\sum_i\ell_i >
 (d+t)\sum_i\ell_i+2ht^2+h(ed+\alpha k)
\]
by \(1000e\le t\le d/1000\) and \(h\ge1000\). Failure of (i) is closed on the locus of full gradient rank. Indeed impose the inclusion into a \(2t\)-space on Grassmannians for this space, \(F\), and \(Q\) of codimension \(ed\), then project from these projective parameter spaces. Thus (i) holds for general positions.

\paragraph{Two large projections.}
The lower bounds on projection ranks in (iii) can fail in a limit. We take a closure in the space of matrices before specializing the points.

For this proof, call an \(h\)-tuple of block diagonal symmetric matrices bad if it fails (ii) or (iii) for some \(F\), using the span of its \(h\) images in place of \(\mathcal H_I(Q)F\). This defines a constructible set over \(\Q\) by elimination, with the finite choices of partition and dimensions understood. Its Zariski closure \(\mathcal B\) is also its Euclidean closure over \(\C\), since a Zariski open dense subset of an irreducible variety is Euclidean dense. The set and closure are invariant under simultaneous changes of basis by congruence within each row.

Suppose our selected tuple of Hessians belongs to \(\mathcal B\). Project all tuples to the symmetric \(V\times V\) blocks and write \(Y\) for the Zariski closure of the projection of the bad set. By Lemma~\ref{le:jets} the map on \(E^h\) to these blocks is onto. By \eqref{eq:budget} and the dimension of its kernel the projected tuple has transcendence degree at least the dimension of the target minus \(h(ed+\alpha k)\). Thus some irreducible component \(X\) of \(Y\) has codimension at most \(h(ed+\alpha k)=o(d^2)\).
Lemma~\ref{le:compress} now makes the restrictions of \(X\) to subspaces of codimension \(o(d)\) in each block Zariski dense in the full product there. These subspaces may depend on the row and the tuple index \(a\), and are fixed as the points of \(X\) vary. The restrictions of bad tuples are therefore dense as well, first in the Zariski topology and then in the Euclidean topology by constructibility. In each row the intersection of the \(h\) subspaces still has codimension \(o(d)\) in \(H\), since \(h\) is fixed and \(k=o(d)\). Keep only this intersection, choosing one common basis in each row.

Consequently, for any prescribed tuple of symmetric matrices on the full rows, one can approach that tuple arbitrarily closely by tuples obtained from bad ones by changing \(o(d)\) rows and columns per block in the adapted bases. Indeed leave the large principal submatrices unchanged and fill the remaining entries from the prescribed matrices. This changes the dimension of the span of the \(h\) images of \emph{any} \(F\) by at most \(ho(sd)=o(B)\), by the rank bound for each difference.

Take the prescribed matrices from Lemma~\ref{le:quantum}. Along such a sequence of modified tuples use a witnessing \(F\) for each original bad tuple, passing to a subsequence fixing the failure type and dimensions. For (ii) the image ranks are at most \(t-B/1000+o(B)\). For (iii) they are at most \(B+o(B)\), with \(t_1,t_2\ge0.98B\). Before taking limits, scale each witness as in Lemma~\ref{le:quantum} so that its row traces approach \((u+v)/2\), where the two integer count vectors may also be fixed on a subsequence. This scaling commutes with the modified tuples. By compactness of the complex Grassmannian take a limit of the scaled witnesses. The upper bounds on the image ranks persist by minors. In (ii) the identity already gives rank \(t\). In (iii) the limiting projection has the prescribed traces, so the trace calculation in Lemma~\ref{le:quantum} gives rank at least
\[
 t+(t_1+t_2-t)/16\ \ge\ (0.98+0.98/16)B .
\]
Both conclusions are impossible for large \(d\). The terms denoted \(o(B)\) above are uniform rank bounds depending on \(d\), while the Euclidean limits are taken for each fixed \(d\).

This excludes membership in \(\mathcal B\) at the specialization. On the full gradient rank locus the existence of a \(Q\) of codimension \(ed\) whose every \(h\)-tuple has Hessians in \(\mathcal B\) is closed. In local bases the defining polynomials must vanish identically on \(Q^h\), and the Grassmannian projection is proper. A failure of (ii) or (iii) would imply this condition. Intersecting the resulting finitely many dense open sets for all choices of rows proves the theorem.
\end{proof}

\section{How many original terms can change?}\label{sec:match}
\begin{lem}\label{le:piv}
Assume the three estimates of Theorem~\ref{th:local}. Suppose \(F\) has dimension at most \(B\) and its projection after removing any at most \(s/2\) rows has dimension at least \(0.995B\). Then its simultaneous Hessian images span more than \(B\) dimensions.
\end{lem}
\begin{proof}
Start with all rows, or with the projection after one deletion of at most \(s/2\) rows. Denote the resulting dimension by \(t_0\). Choose rows one by one, each increasing the rank of the projection onto the chosen set by at least \(q\), until that rank reaches \(0.98B\) or no such row remains. This uses at most \(B/q\le s/2\) rows.

If the process stops at rank \(t<0.98B\), estimate (ii) gives at least \(t-B/1000\) image dimensions there. The kernel of that projection has dimension \(t_0-t\), and projection to each remaining row has rank below \(q\). Apply the successive projections of Figure~\ref{fig:pivots}. While the remaining dimension is at least \(R_0\), choose one row of rank at least \(R_0\) if possible. Otherwise accumulate rows increasing the projection rank until it reaches \(R_0\). This uses at most \(R_0\) rows with rank below \(2R_0\le q\). Keep the kernel for the next step. By (i) each group contributes more than twice its rank, and the images vanish on earlier groups. Thus we get at least
\[
 t-B/1000+2(t_0-t-R_0)>B
\]
dimensions. Projection of images agrees with taking images on the projection, so this lower bound holds on all rows.

If the first selection reaches \(0.98B\), delete its rows and repeat on the projection of the original \(F\) to the remaining rows. In case of a second success the union gives more than \(B\) image dimensions by (iii).
\end{proof}

\phantomsection\label{sec:changes}
\begin{proof}[Proofs of Theorems~\ref{th:weights} and~\ref{th:waring}]\phantomsection\label{pf:weights}\label{pf:waring}
We work in both settings with \(m=m_d-e\) as in Section~\ref{sec:normal}, writing \(d=D\) for forms. Pad by adding identical general terms to both sides if necessary. The discrepancies on original lines are unchanged. In the homogeneous comparison absorb coefficients into vectors by taking roots and discard zero terms. Use \(a_i\) for the original vectors or affine lifts and \(Y\) for the competing list. Put \(H=\C^d\) in the homogeneous setting and \(H=\{0\}\times\C^d\) in the affine setting. Then
\[
 T_A=\sum_i a_i^{r-1}H,\qquad \dim T_A=md,\qquad
 T_A\subset T_Y,\qquad \dim(T_Y/T_A)\le ed .
\]
Indeed the rank follows from Theorem~\ref{th:interp} or Alexander--Hirschowitz, and the inclusion from differentiating the identity over the field generated by the fixed coefficients. The annihilator \(Q=K_Y\) thus has codimension at most \(ed\) in \(K_A\).

Suppose \(b=1000e\) competing vectors \(v_j\) have \((r-1)\)-st powers independent modulo the original powers. Compare
\begin{equation}\label{eq:rel}
 \sum_i a_i^{r-1}f_i=\sum_{j=1}^b v_j^{r-1}g_j,\qquad f_i,g_j\in H .
\end{equation}
The space of admissible tuples \(g\) has dimension at least \((b-e)d\), and each determines \(f\) uniquely. Let \(F\) consist of these \(f\), taking their images modulo each \(\C a_i\) in the homogeneous case. Differentiate \eqref{eq:rel} in the original positions and then pair with \(P\in Q\). Since its gradients vanish on both lists, the terms in derivatives of \(f,g\) disappear, giving
\[
 \sum_i (\HH P(a_i)f_i)^\top\mathrm da_i
 =\sum_j (\HH P(v_j)g_j)^\top\mathrm dv_j .
\]
Here in affine notation take the last \(d\) coordinates in both arguments. A single extension of the derivations to the field containing the two lists and a basis of relations suffices. Thus \(\mathcal H_{\{1,\ldots,m\}}(Q)F\) is contained in the row space of the derivatives of the \(b\) vectors and has dimension at most \(B=bd\).

\paragraph{Deleting rows.}
Let \(I\) be any set of at most \(s/2\) original rows. Consider the kernel of the projection from the admissible \(g\)'s to the remaining \(f\)-coordinates. In the affine case every such \(f\) is supported on \(I\). In the homogeneous case \(f_i=\lambda_i a_i\) off \(I\). The joint support of these scalars has size \(O(b+s)\). Indeed take a general kernel element attaining the whole support of size \(t\). In
\[
 \sum_{i\notin I}\lambda_i a_i^r=\sum_j v_j^{r-1}g_j-\sum_{i\in I}a_i^{r-1} f_i
\]
differentiate in the \(td\) active original coordinates. Variations of the powers have rank \(td\), while the other variations factor through the \(t\) scalars and \(2b+|I|\) vectors. Hence \(td\le t+(2b+|I|)d\).

In both settings span all active originals, all originals on \(I\) and the \(v_j\) by a space \(W'\) of dimension \(O(b+s)\). The part of \eqref{eq:rel} with one factor outside \(W'\) gives
\[
 \sum_{i\in I}a_i^{r-1}\otimes(f_i\bmod W')
  =\sum_j v_j^{r-1}\otimes(g_j\bmod W').
\]
Independence modulo the original powers puts each \(g_j\) in \(W'\). Hence the projection retains dimension at least \((b-e)d-O(b(b+s))\ge0.995 B\) since \(b,s=o(d)\). Also \(\dim F\le B\). Lemma~\ref{le:piv} contradicts the bound on the Hessian images.

\paragraph{Collecting the remaining powers.}
Fewer than \(b\) selected right powers together with the original powers therefore span every right \((r-1)\)-st power. Let \(U\) span the selected vectors and \(l=\dim U<b\). Express \(y^{r-1}\) of any competing point with these generators. The active original vectors are independent. Otherwise, writing \(D'=d\) for forms and \(D'=d+1\) for lifts, there are \(t>D'\) active terms. Differentiate the resulting identity of degree \(g=r-1\) in the active originals, adjoining their coefficient directions to include radial directions for lifts. By Alexander--Hirschowitz this gives
\[
 \min\left\{tD',\binom{D'+g-1}g\right\}\le t+bD'.
\]
Indeed the variations factor through \(t\) coefficients and at most \(b\) arbitrary powers with coefficients absorbed. The original affine directions give general projective points. More explicitly, add the \(t\) radial directions to the span of the derivative equations. They lie in the same \(t\)-space of powers already allowed for the coefficient variations. The inequality is impossible since \(b=o(d)\) and \(t\le m\sim d^g/(g+1)!\).

By independence, contracting with a functional vanishing on \(U+\C y\) puts each active original in that space. For \(y\notin U\) at least one active original lies outside \(U\). If its line modulo \(U\) has a unique representative among the originals, contraction by a functional killing \(U\) but nonzero on \(y\) gives the same original line. At most \(l\) lines modulo \(U\) have several representatives. Otherwise take disjoint pairs on \(l+1\) such lines and subtract proportional projections. This gives \(l+1\) independent differences in \(U\), since \(2(l+1)\le D'\). Every new line therefore belongs to one space of dimension at most \(2l\), obtained by adding one representative per repeated line to \(U\). Contract the degree \(r\) identity with every functional killing this space. Independence of the original powers of degree \(r-1\), by simple evaluation, puts all changed original vectors in this space. General position gives their independence.

\paragraph{Counting changes.}
Collect terms and subtract all original totals. Let \(t\) changed original lines and \(z\) new lines remain. Split their \(r\)-th powers into connected components, each admitting no partition into two nonempty subfamilies with independent spans. In each part the relation still holds. For lift rank \(l'\) and counts \(t',z'\) the splitting theorem of Lovitz and Petrov \cite[Theorem~4]{LP} gives
\[
 r(l'-1)+1\le t'+z'-1 .
\]
Since \(t'\le l'\) and \(l'\ge2\), we obtain \(z'-t'\ge (r-2)(l'-1)\) and \(t'\le 2(l'-1)\). The \(m-t\) unchanged lines each require a term, so \(z-t\le e\). This proves \(t\le2\lfloor e/(r-2)\rfloor\). At most \(e-(z-t)\) unchanged totals can use multiple terms. Since \(z-t\ge t\) when \(r\ge4\), at most \(e\) originals can be missing individually.

Splitting each of \(e\) original terms into two equal halves attains the latter bound. For the first, use disjoint pairs \(a,b\). On their projective line any \(r+2\) distinct powers have one dependence with all coefficients nonzero by the Vandermonde determinant. Rescale the first two vectors in a model dependence to give coefficient one, then send them to \(a,b\) by a linear isomorphism. This replaces two terms by \(r\) new ones. Repeat \(\lfloor e/(r-2)\rfloor\) times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:edit}]\phantomsection\label{pf:edit}
For \(J=0\) use Theorem~\ref{th:main}. When \(n\le J\) the assertions follow by replacing all rows. Otherwise pad to \(J\) insertions by replacing points by themselves. Move the first insertions to the right with negative signs, comparing \(m=n-J\) original terms to \(m+2J\) prescribed terms. The lifted powers agree since both edited lists have length \(n\). Theorem~\ref{th:weights}, reducing the constant to allow \(e=2J\), applies.

Cancel common edited points with multiplicity, prioritizing untouched originals on both sides. Each untouched first original remaining has a discrepancy in the comparison, so their lifts are independent. If both original lists are generic the same holds on the other side. Split the remaining powers into connected components as above. The first coordinate gives equal lengths \(M'\) in each component, counting multiplicity. Since a linear functional separating the distinct points would recover both lists from the first \(M'\) power sums by Newton's identities, \(M'\ge r+1\). If \(h'\) is the lift rank then
\[
 r(h'-1)+1\le2M'-1,\qquad
 h'\le 1+\frac{2M'-2}{r}\le\frac{3M'}{r+1}.
\]
Let \(a_0\) be the number of first insertions in a component. Its untouched first originals number at most \(h'\). Consequently
\[
 a_0\ge M'-h'\ge r-2,\qquad
 2a_0\ge (r-2)(h'-1).
\]
The first inequality uses \(M'\ge r+1\) and the bound \(h'\le3M'/(r+1)\). There are at most \(b\) components. If \(b=0\) the edited lists are identical up to order. In particular for \(J<r-2\) even the insertions are recovered as part of the edited multiset. Otherwise at most \(b+\lfloor 2J/(r-2)\rfloor\) untouched originals remain after cancellation. Adding the \(J\) discarded rows proves (i).

For (ii) let \(a'_0\) count the second insertions in the same component. Among the cancelled pairs at most \(2J-\sum(a_0+a'_0)\) can use an insertion. Thus the number of differences is at most
\[
 2J+\sum (M'-a_0-a'_0)
 \ \le\ 2J+\sum (h'-a_0).
\]
Each summand on the right is at most \(1-(r-4)a_0/(r-2)\le5-r\). This proves the upper bounds in (ii). For \(r\ge6\) every residual component would give a strictly negative summand.

For (i) use two regular \((r+1)\)-gons on the circle, rotated relative to each other through \(\pi/(r+1)\), as in Figure~\ref{fig:poly}. Their sums agree through degree \(r\) since all nonconstant frequencies have absolute value at most \(r\). Map three vertices affinely to three general points and insert the remaining \(r-2\) vertices in place of freely chosen rows. Three vertices on the other polygon are also generic because the change of affine frame is invertible with algebraic coefficients. Repeat on \(b\) disjoint groups. Replace another \(u\) unrelated points by fresh ones. All other rows can be common.

For (ii) one edit on each side can always remove two agreements. Start with two disjoint pairs and replace the second point in each pair by the first point of the other pair. For \(r\ge5\) use \(J\) such pairs. For \(r=4\) use \(b\) pairs of pentagons as above, with fresh discarded points on each side, and then \(u\) pairs of points. The number of differences is \(5b+2u=2J+b\). For \(n<B\) and \(r=4\) use \(\lfloor n/5\rfloor\) pentagon groups. If this equals \(b\) the remainder is at most \(2u\). Otherwise at least two edits remain for at most four points. Use disjoint pairs and, if needed, replace one last row on both sides by a common point. The same pairs and singleton suffice for \(n<2J\) at every degree.
\end{proof}

\subsection{All extremal changes at multiples of the edit cost}
The planar identity which remains at equality is an ideal
Prouhet--Tarry--Escott identity. Alpers and Tijdeman \cite{AT}
study the two-dimensional problem on the integer lattice. Here
the plane and the two real sets arise from the equality constraints
on the edited rows.

\begin{thm}\label{th:polygons}
Under Theorem~\ref{th:edit}(i), let \(J=(r-2)b>0\).
If a representation of the report loses \(J+3b\) original points,
then, after cancellation, the two edited lists split into \(b\)
pairs of disjoint regular \((r+1)\)-gons under invertible affine
maps onto their respective planes. Each pair uses the same map
on both sides and has three untouched original points on the first
side. Conversely these configurations realize the bound when the
discarded points are fresh and no unintended coincidences occur.
\end{thm}
\begin{proof}\phantomsection\label{pf:polygons}
Use the cancellations and components from the preceding proof.
There are at most \(b\) components, and their total number of
untouched first points is at most the number of components plus
\(2J/(r-2)\). Equality requires exactly \(b\) components and all
\(J\) insertions there. Each component therefore uses exactly
\(r-2\) insertions. Its lift rank is at most three and each of its
lists has size at least \(r+1\), so it has rank three, three
untouched points and size \(r+1\) on both sides. The splitting
bound on the number of distinct lines is now \(2r+2\).
All points are distinct in their common real affine plane.

Put \(m=r+1\). The signed difference of the two \(m\)-point
sets annihilates every polynomial of degree at most \(m-1\).
Thus no point can be separated from the others by such a polynomial.
All \(2m\) points lie on a conic. Otherwise choose six independent
evaluation rows on polynomials of degree at most two. If no three
points are collinear, separate one of the six by a quadratic
vanishing at the other five and multiply by the \(m-3\) lines
pairing the remaining \(2m-6\) points. This gives a contradiction.

To justify the collinearity case, remove a line containing at least
three points. Multiplication by its equation shows that the at most
\(2m-3\) remaining points admit no separator of degree \(m-2\).
They must be collinear. Indeed, for a noncollinear set of at most
\(2a+1\) points one can separate some point with \(a\) lines.
If a line contains at least \(a+1\) points, take a point off it and
cover the other off-line points individually. Otherwise fix a point
and pair the others across distinct directions through it, leaving
singletons as needed. There are at most \(2a\) others and at most
\(a\) per direction, so \(a\) groups suffice. For instance add
dummy singletons to reach \(2a\), sort by direction and pair entries
\(a\) places apart.

Two lines are impossible here. Both sets span the plane by equality
of their first two moments and the rank-three condition. For intersecting
lines use a coordinate vanishing on one and separating points of the
other. At most \(m-1\) nonzero values occur per side, so Newton's
identities after padding with zeros give equality, contradicting
disjointness. For parallel lines a linear selector gives equal counts
on each line. On the less populated one its product with powers of
a separating coordinate gives the moments through degree \(m-2\),
enough to recover those points. This also excludes a reducible conic.

On a parabola, parameterized by \((t,t^2)\), the available moments
include powers through \(2m-2\), again impossible. On a hyperbola
\((t,1/t)\) the two lists have the same elementary symmetric functions
\(e_1,\ldots,e_{m-1}\) in the parameters and likewise in their
reciprocals. Distinct products \(e_m\) would force all these intervening
functions to vanish, since the reciprocal functions are
\(e_{m-j}/e_m\). A binomial of degree \(m\ge5\) cannot have \(m\)
distinct real roots. Equal products would give identical lists.

The remaining conic is an ellipse. Map it affinely to the unit circle.
For the complex coordinates the same reciprocal argument applies
since the reciprocals are the conjugates. Distinct products now force
both sets to be the roots of \(z^m=\zeta\) for their respective
unit constants \(\zeta\). These are the claimed regular polygons.
The converse is the frequency calculation above.
\end{proof}

\section{Disjoint Waring decompositions from the first count}\label{sec:disjoint}
We now prove the converse to the persistence result of Theorem~\ref{th:waring}. There is no restriction on the number of extra terms in this direction.

\begin{thm}\label{th:disjoint}
For fixed \(r\ge4\), all sufficiently large \(D\), and all \(m,e\ge1\) with
\[
 (m+e)D\ge\binom{D+r-1}r,
\]
a generic sum of \(m\) powers of degree \(r\) on \(\C^D\) has a decomposition of length \(m+e\) on distinct lines disjoint from all the original lines. Over \(\R\) this holds on a nonempty open set of lists with nonzero scalar coefficients, allowing signs on both sides. For odd degree one can absorb all coefficients in the real vectors.
\end{thm}

\begin{proof}\phantomsection\label{pf:disjoint}
Write \(g=r-1\) and \(A_D=\binom{D+r-1}r/D\) throughout this section.

\paragraph{Large numbers of extra terms.}
There is a constant \(C_r\) for which \(e\ge C_rD^{g-1}\) suffices without a count assumption. Move all the input vectors by multiples of a fixed general vector \(v\) to obtain distinct lines avoiding the originals. The difference of the two sums is \(vQ\) with \(Q\) of degree \(g\). Every such \(Q\) is a sum of at most \(2\binom{D+g-2}{g-1}\) powers of degree \(g\) with scalar coefficients. Indeed take vectors whose powers of degree \(g-1\) form a basis by simple evaluation. The differential of the sum of their \(g\)-th powers is onto, since products of the basis with arbitrary vectors span the target. Differences of two elements of its image therefore cover a neighbourhood of zero, and scaling proves the claim over either field.

Express each product \(vw^g\) in a plane containing \(v,w\) using \(r+1\) powers on fresh lines by binary Vandermonde interpolation. For any nonzero binary form the lines may be chosen to make all coefficients nonzero. Indeed the powers span the space, so a basis chosen from them can replace any one of its members by the given form on a nonempty open set of choices. One can also use any larger number of terms by first subtracting powers on fresh lines. For zero difference use a dependence on \(r+2\) fresh lines and the same extension. This gives exactly \(m+e\) terms for a sufficiently large \(C_r\).

\paragraph{A regular sum with a much shorter expression.}
We need a family in which the longer sum has independent derivatives even though its tensor has small rank. For an odd integer \(a\) let \(H=\mathbb Z/a\mathbb Z,\ G=H^g,\ q=a^g\). With \(e_i\) the coordinate vectors of \(G\), set
\[
 K=\bigcup_{i=1}^g H e_i\ \cup\
 \bigcup_{i\ne j,\ \epsilon=\pm1}(\epsilon e_i+H e_j),\qquad l=|K|=O_r(a).
\]
Use the real space of arrays satisfying \(z_{-b}=\overline {z_b}\) on \(K\). In the coordinate basis \(E_b\) of its complexification put
\[
 z_x=\sum_{b\in K}\exp(2\pi\mathrm i\, x\cdot b/a)\,E_b,\qquad x\in G .
\]
These are real vectors. The \(ql\) derivative columns \(z_x^g E_b\) are independent. Indeed Fourier transformation in \(x\) separates the system by the total index \(c\in G\) of a monomial of degree \(r\). In each part a relation amounts to a function \(f\) on \(K\) with
\[
 \sum_{i=1}^r f(b_i)=0\qquad\text{whenever }\sum_i b_i=c .
\]
This follows by expanding a monomial with multiplicity and dividing by its multinomial coefficient, since every occurrence can be the distinguished derivative coordinate.

Fix \(i\) and use two summands on its axis, \(t e_i,(c_i-t)e_i\), with the others \(c_j e_j\), \(j\ne i\). Move one of the latter by \(e_i\) and the second summand by \(-e_i\). Subtraction shows that the unit difference of \(f\) on the \(i\)-th axis is constant. It vanishes by periodicity. All axes therefore have the same constant, which is zero by the relation. Any remaining point can be completed to total \(c\) with \(g\) axial points. Thus \(f=0\). In particular the \(z_x^g\) are independent.

By character orthogonality the tensor \(\sum_x z_x^r\) uses only monomials of total index zero. Its signed real rank is \(O_r(a^{r-2})=o(q)\). To see this, partition \(K\) into \(g\) classes stable under negation, each contained in the union of a bounded number of lines parallel to its axis. Assign each pair \(b,-b\) together to any available direction. For monomials meeting at least two classes, first fix a line for each factor. The index equation determines two of the free coordinates in different directions, leaving at most \(a^{r-2}\) choices. A monomial and its conjugate use a bounded number of real powers by expanding the real part and polarizing products of real linear factors. For the terms in just one class \(i\), take the sum of the powers of the projected vectors. For fixed \(x_i\) the projection varies in a real subspace of bounded dimension, since the restriction on each line is a fixed vector times a scalar phase. Thus each of the \(a\) choices costs only a bounded number of real powers. This proves the rank estimate.

For sufficiently large \(a\) write the sum using at most \(q/4\) signed real powers. All the lines can avoid the \(z_x\), since the monomial expansions use bounded coordinate supports and each individual class is proper. Include \(\lfloor q/8\rfloor\) cancelling pairs of signed powers on directions whose \(g\)-th powers are independent modulo the \(z_x^g\). There is room since \(l\ge g(a-1)+1\) and \(\binom{l+g-1}g/q\) has lower limit at least \(g^g/g!>2\). Splitting terms into nonzero parts gives any prescribed shorter length \(q-j\) with \(1\le j\le q/4\).

\paragraph{Placing the blocks.}
Suppose \(m+e=\lceil A_D\rceil,\ e\le C_rD^{g-1}\). Distribute \(e\) as evenly as possible among \(b=\min(e,\lceil\log D\rceil)\) blocks. Use the same least odd \(a\) above a fixed sufficiently large threshold with \(q\ge4\lceil e/b\rceil\). Enlarge \(l\) to the next multiple \(k\) of \(r!\), using zeroes on the extra coordinates. We have
\[
 bk=o(D),\qquad bq=O_r(D^{g-1}),\qquad q=o(D^{g-1}).
\]
Indeed \(a=O_r(1+(e/b)^{1/g})\), and bounded \(b\) forces bounded \(e\) for large \(D\). Place the blocks in disjoint \(k\)-spaces. Use \(q\) terms per block on the longer side and the shorter expression for the assigned \(j\) on the other. Complete both sides with the same \(L=\lceil A_D\rceil-bq\) general terms.

The derivative on the longer side is onto. Induct by adding one block at a time, starting on the unused coordinates by Alexander--Hirschowitz. At an intermediate dimension \(d=D-o(D)\) use \(p=d-k,\ M=\lceil A_p\rceil,\ R=\lceil A_d\rceil-M\). Specialize \(M\) positions to \(u=0\), including the \(t_0\) terms from earlier blocks. Of the \(R\) remaining positions take the \(q\) new specified vectors at \(v=0\), the rest general. The restriction to \(u=0\) is forced to vanish by induction. We verify the remaining equations on the space \(W\) of Section~\ref{sec:normal}.

The \(qd\) new derivatives are independent on \(W\) by the Fourier calculation, with the extra directions using independence of the \(g\)-th powers. One can independently prescribe the \(kt_0\) old normal derivatives by \(\sum u_i T_i(v)\) using independence of the earlier \(g\)-th powers. The \(R-q\sim k g p^{g-1}/(g+1)!\) general ambient gradients can still be prescribed by Lemma~\ref{le:ambient}, requiring each \(T_i\) to vanish on the span of the earlier blocks. Here are the details. The terms \(u_i^2 L_i(v)\) and \(u_iT_i(v)\) have zero derivative at the new vectors because \(g-1\ge2\). The earlier span has dimension \(o(p)\). The forms \(T_i\) vanishing on it allow arbitrary gradients on their own group. Specialize the tangential positions in this group to a complement of dimension \(p-o(p)\). There the strict margin in Lemma~\ref{le:ambient} still gives all gradients within the complement. Terms linear in an earlier coordinate times a form of degree \(g-1\) on the complement give all the transverse derivatives by simple evaluation. This proves the rank at general positions. Vanishing on the earlier span costs \(o(p^g)\) parameters, so the free forms can still prescribe all the simple evaluations on other groups.

Before the \(M-t_0\) general old points the dimension remaining is
\[
 \binom{d+r-1}r-\binom{p+r-1}r-Rd-kt_0
 = k(A_p-t_0)\le k(M-t_0).
\]
Normalize a hypothetical surviving nonzero member by one coefficient. Apply the zero-set calculation of Lemma~\ref{le:normal} with \(M-t_0\sim p^g/(g+1)!\). Its normal entries cannot all vanish, by injectivity using the \(R-q\) general points. If their span has dimension \(k\), the normalization contradicts the last dimension display. For dimension \(0<j<k\) use \eqref{eq:saving} on just the general ambient points. The first case there still uses the same leading equivalent for their number. In the second case ignoring the \(q\) marked points costs at most \(qd=o(p^g)\) extra dimensions in \eqref{eq:size}. The change \(jt_0=o(p^g)\) and choice of a \(j\)-space also fit within the saving. This contradicts the required \(j(M-t_0)\) parameters, proving surjectivity. These estimates are uniform through the induction since the same bounds apply at every intermediate dimension.

\paragraph{Removing common lines.}
At the constructed pair the equality of the two sums defines a smooth local manifold projecting submersively onto the shorter list, keeping the signs fixed. If the velocities of a common pair could differ only radially, the same would hold for every pair by symmetry of ranks on the general common positions. Thus modulo all radial and block contributions the common directions would contribute \(L(D-1)\) independent dimensions. The \(L\) radial powers are independent modulo block contributions by projecting to the \(D-bk\) unused coordinates and using simple evaluation. In each block derivatives outside it give at least \((q+\lfloor q/8\rfloor)(D-k)\) independent products from the long list and the cancelling pairs. These are independent across blocks since \(g\ge2\) factors identify a unique block. But
\[
 LD+b(q+\lfloor q/8\rfloor)(D-k)>\binom{D+r-1}r
\]
for large \(D\). This contradiction allows a single tangent vector to separate every pair, by avoidance of finitely many proper subspaces. A short curve gives disjoint lines with the longer differential still onto. Its lines remain distinct. Projection yields the real open set, including variations of coefficients by rescaling.

If \(m<\lceil A_D\rceil<m+e\), use just \(\lceil A_D\rceil-m\) extra terms first. If \(m\ge\lceil A_D\rceil\), start with \(\lceil A_D\rceil-1\) original terms and one extra, then append common terms, moving the original copies off their lines and correcting with the longer differential. In either case any surplus can be inserted on fresh lines with sufficiently small nonzero coefficients, solving with that same differential. Finally absorb the fixed signs over \(\C\) by taking roots. A real open set after these fixed complex scalings is Zariski dense. Existence of the disjoint decomposition is constructible, so the result holds for generic complex inputs.
\end{proof}

\begin{cor}\label{co:profile}
Put \(R=\lceil\binom{D+r-1}r/D\rceil\). Let \(2\le m<R\), and mark any \(t\) of the \(m\) lines of a generic complex sum, \(1\le t\le m\). Put
\[
 b_t=\min\{(r-2)\lceil t/2\rceil,\ R-m\}.
\]
Whenever \(b_t\le c_rD\), the shortest decomposition omitting all the marked lines has length \(m+b_t\). It can be chosen nonredundant, meaning that no proper subset of its powers spans the tensor. In particular if \(R-m\le c_rD\) the formula holds for every \(t\) and the shortest disjoint length is \(R\). For every \(2\le m<R\) the shortest different nonredundant decomposition has length \(\min(m+r-2,R)\).
\end{cor}
\begin{proof}\phantomsection\label{pf:profile}
At length at most \(m\) use generic identifiability \cite[Theorem~1.1]{COV}, whose exceptional dimensions are excluded here. A shorter alternative omitting the marked lines with \(e>0\) extra terms would have \(e<b_t\). It lies strictly below the count and Theorem~\ref{th:waring} gives \(t\le2\lfloor e/(r-2)\rfloor\), a contradiction. If the minimum uses \(R-m\), apply Theorem~\ref{th:disjoint}. Otherwise replace disjoint pairs by the binary construction in Theorem~\ref{th:waring}. For odd \(t<m\) include one unmarked line in the pairs.

If \(t=m\) is odd, leave three originals for a single replacement. Take \(2r+2\) distinct points on the conic \((1,z,z^2)\). Their \(r\)-th powers have one relation with all coefficients nonzero since their coordinates include every power from zero to \(2r\). Absorb the first three coefficients by roots, then send the three resulting independent vectors to the three originals by a linear map. This replaces three powers by \(2r-1\) powers, costing \(2(r-2)\) extra terms. The choices avoid other original lines by generality. Thus the same formula holds. A proper subset spanning the tensor would contradict minimality under the omissions. Finally a distinct nonredundant decomposition must omit an original line, since otherwise the originals alone span the tensor and their coefficients are unique by independence. Take \(t=1\).
\end{proof}

\section{Mean estimation after the replacements}\label{sec:inference}
Write \(S=S_{\boldsymbol 1}\).
Let the \(n\) observations be independent, with densities and finite second moments. Write \(\mu\) for the mean of the uniform mixture of their laws and \(\sigma^2\) for the operator norm of its covariance. The replacement rule can depend on the entire sample.

\begin{thm}\label{th:stat}
For \(d\to\infty,\ d=o(n),\ 0\le J\le c_rd,\ n+J<A_d\), a Borel decision using only \(S\) achieves squared error at most \(C_\ell\sigma^2d/n\) with failure probability at most \(e^{-\ell d}\), for any fixed \(\ell>0\). This is the full-sample minimax order.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{th:stat}]\phantomsection\label{pf:stat}
The genuine sample is generic almost surely. Take any representing list for the observed moments, using for instance the lexicographic minimum of the compact fibre. This is Borel by real quantifier elimination, with an arbitrary choice off the image. By Theorem~\ref{th:edit}(i), this list differs from the original in at most \(L\le3J\) rows after a permutation.

On a fixed half-net of at most \(5^d\) unit directions compute the average after trimming \(s=\lceil C_\ell' d\rceil\) observations from each end in that direction. To see its accuracy, fix a direction and write \(Z_i\) for the original projections centred at the projected mixture mean. We have \(\sum_i\mathbb E Z_i=0,\ \sum_i\mathbb E Z_i^2\le n\sigma^2\). Clip the \(Z_i\) for the analysis to \([-T,T]\) with \(T=4\sigma\sqrt{n/s}\). The expected count outside is at most \(s/16\), and the bias in the clipped sum is at most \(n\sigma^2/T\). Bernstein's inequality for the count and the clipped sum gives, outside probability \(O(e^{-c_1 s})\), at most \(s/2\) outside and a clipped sum of modulus \(O(\sigma\sqrt{ns})\). Since \(3J<s/2\), all retained observations in the representing list are in the interval after centring. Its trimmed sum differs from the original clipped sum by at most \((2s+6J)T\). This proves simultaneous directional error \(O_\ell(\sigma\sqrt{d/n})\) by taking \(C_\ell'\) sufficiently large. Minimize the maximum discrepancy from these averages over proposed means, with ties broken by minimum norm. The half-net bounds the Euclidean error by four times the directional tolerance. This proves the bound without knowing \(\sigma\).

The same trimming argument applied directly to the edited rows gives this order for full data whenever \(J=O(d)\). For the reverse bound take normal laws with covariance \(I_d\) and means separated by \(c_\ell\sqrt{d/n}\), making no edits. The minimum sum of testing errors is \(2\Phi(-c_\ell\sqrt d/2)\) by projection on the line of the means, with \(\Phi\) the standard normal distribution function. For sufficiently small \(c_\ell>0\) this exceeds \(2e^{-\ell d}\). Thus the full-data order is sharp.
\end{proof}

Here is a finite comparison for identically distributed observations which explains the statistical significance of the row count.
Let \(M_s(\eta)\) be the infimum squared radius for a Borel estimate of the mean from \(s\) independent observations of one law with a density and covariance bounded by \(I_d\), uniformly at failure probability \(\eta\). Let \(V_{n,J}(\delta)\) denote the corresponding value using only \(S\) after up to \(J\) arbitrary edits. We also use the convention of no given scale, dividing squared error by the operator norm of the covariance in both definitions.
\begin{prop}\label{pr:thin}
With \(B\) as in Theorem~\ref{th:edit}(ii), take integers \(l\ge2,\ 1\le s\le n-(l-1)B\) and \(p_*=\binom{n-(l-1)B}s/\binom ns\). Then in either convention
\[
 M_n(\delta)\le V_{n,J}(\delta)
 \le\frac l{l-1} M_s(\delta p_*/l).
\]
\end{prop}
\begin{proof}\phantomsection\label{pf:thin}
The left inequality follows by making no edits. Use any full-sample decision on \(s\) rows at failure probability \(\delta p_*/l\). At each observed summary consider all closed balls for which some compatible generic original list gives conditional probability less than \(p_*/l\) of the decision falling outside the ball, when fed \(s\) uniformly sampled distinct rows in random order. The ball on the true mean with the guaranteed radius (including the scale factor if needed) is retained except on an event of probability at most \(\delta\), by Markov's inequality on the original sample.

Any \(l\) retained balls intersect. Indeed order their witnessing lists with at least \(n-(l-1)B\) common rows aligned by comparison with the first. Use the same random indices throughout. The inputs coincide with probability at least \(p_*\), while the union of failures has smaller probability.

For completeness the whole family intersects after dilation of radii by \(\sqrt{l/(l-1)}\). For finitely many balls of positive radii minimize the largest squared distance divided by squared radius, with value \(R^2\). The minimizer \(a\) is a convex combination of the active centers, since otherwise there is a strict descent direction. Draw \(l\) independent active balls with these probabilities, and call their average center \(\bar c\). Then
\[
 (l-1)R^2\mathbb E r^2
 =\mathbb E\sum_i\|c_i-\bar c\|^2
 \le l\mathbb E r^2
\]
by comparison with a common point. Approximate zero radii from above and use compactness, fixing one ball for an infinite family.

A Borel choice can be made as follows. Map decision space into the open unit ball by \(x\mapsto x/(1+\|x\|)\). For each fixed closed dyadic cube in the enclosing compact box, failure of the enlarged family to meet inside that cube has a finite witness by compactness. For given finitely many balls this failure is open in their parameters. Thus the failure sets are analytic, as the witnessing lists and edits are Borel conditions with auxiliary variables. At each subdivision the failures of the children have empty intersection on the Borel set assigned to their parent. By the separation theorem for analytic sets they have Borel supersets with empty intersection (separate each in turn from the intersection of the others). Choose the first child outside its enlarged failure set. The nested cubes yield a Borel choice, returning zero if the limit is on or outside the sphere, possible only for the empty family. Taking infima proves the bound.
\end{proof}

In particular suppose \(J=o(d),\ d=o(n)\) and \(\log(1/\delta)/d\to\lambda\in(0,\infty)\). Wherever the normalized clean value \(nM_n(\delta)/d\) has a continuous limit as a function of this ratio throughout this asymptotic regime, the edited value has the same limit below the count. Indeed take \(s=\lfloor(1-\rho)n\rfloor\) for fixed \(0<\rho<1\), so \(p_*\ge(\rho/2)^{(l-1)B}=\exp(-o(d))\). Then send \(\rho\) to zero and \(l\) to infinity.

\section{The first overdetermined gradient system}\label{sec:ceil}
Write \(n_d=\lceil A_d\rceil\) and \(\beta_d=n_d-A_d\). The proof of Theorem~\ref{th:interp} also controls the possible failure of maximal rank on the other side of the count.

\begin{thm}\label{th:ceil}
On a general list of length \(n_d\), the kernel dimension of the gradient map is eventually a bounded nonincreasing function of \(\beta_d\) alone. On \(n_d+1\) or more general points the kernel is zero. Consequently the distribution of \(S_w\) has a Lebesgue density there for every joint density of the sample and any prescribed nonzero real weights.
\end{thm}
\begin{proof}\phantomsection\label{pf:ceiling}
Denote the generic kernel dimension at \(n_d\) by \(b_d^+\). Take a fixed positive \(k\) and \(p=d-k\), with \(\beta_p\le\beta_d\). Use the construction of Section~\ref{sec:normal} with \(M=n_p,\ R=n_d-n_p\). Now
\[
 \dim E=N_d-N_p-Rd=kM+\beta_p p-\beta_d d\le kM.
\]
We claim that \(E_0=0\). The leading equivalents of \(R,M\) are unchanged. In Lemma~\ref{le:normal} for \(h=1\), injectivity and the zero-set bound use just these equivalents. The partial projections still satisfy \eqref{eq:saving}. Indeed the first case again uses only these equivalents, and in the second case the upper bound on \(\dim E\) is stronger. Neither argument uses divisibility of \(k\). For full projection a nonzero member normalized by one coefficient costs at most \(kM-1\) parameters, contradicting \eqref{eq:low}. This proves the claim.

Restriction to the old \(p\)-space on this specialization is thus injective on the kernel and takes it into the old kernel, so \(b_d^+\le b_p^+\). Taking \(k=r!\) first gives eventual stabilization in each residue class. Comparing any two classes in the indicated order by a fixed positive difference \(k\le r!\) proves the first assertion. In particular the largest eventual value occurs at integer equality, since \(A_d\) is integral for \(d\equiv-1\pmod{r!}\) by evaluating the polynomial at \(-1\).

Let \(C\ge1\) bound \(b_d^+\). Every nonzero member of the kernel at \(n_d\) general points has critical locus of codimension at least \(C\) for large \(d\). Indeed if its partial derivatives span at least \(C\) dimensions, apply the common zero-set estimate of Lemma~\ref{le:normal} to \(C\) independent derivatives through \(n_d\) points. The singular-locus estimate there with \(2C\) in place of \(2hk\) costs only \(O_{r,C}(d^{g-1})<n_d\) parameters. Otherwise the polynomial depends on fewer than \(C\) linear coordinates. Indeed the space of constant linear relations among the partial derivatives gives at least \(d-C+1\) independent directions with zero directional derivative. Such polynomials cost \(O_{r,C}(d)\) parameters and a nonconstant one imposes at least one condition per point, which excludes them. Taking the union of critical loci over a projective space of dimension at most \(C-1\) leaves a proper subset. One further general point therefore kills the entire kernel. Surjectivity of the moment differential follows by transposition and column scaling. The submersion theorem on the open set of maximal rank proves absolute continuity.
\end{proof}

\begin{prop}\label{pr:contact}
Suppose \(b=b_d^+>0\). On a general list of length \(n=n_d\), the common critical locus of the kernel polynomials has at each marked point local dimension at least
\[
 h+1,\qquad h=nd-N_d+b .
\]
\end{prop}
\begin{proof}\phantomsection\label{pf:contact}
Use the unweighted moment map \(S\), let \(D=\mathrm d S_{\xx}\) and map the list to its kernel \(K=(\im D)^\perp\) by \(\Gamma\). On the open set of constant maximal ranks for \(D\) and \(\mathrm d\Gamma\), the tangent space to a fibre of \(\Gamma\) is
\[
 \ker\mathrm d\Gamma_{\xx}=\bigoplus_i T_i,\qquad
 T_i=\bigcap_{P\in K}\ker\HH P(x_i).
\]
Indeed for a local section \(P\) of the kernel bundle,
\(\nabla\dot P(x_i)=-\HH P(x_i)\dot x_i\), and \(\dot P\bmod K\) gives the derivative of the subspace on \(P\). Locally the fibre is the product of the common critical loci, since inclusion of \(K\) implies equality by dimension. It is smooth by the constant rank theorem. Thus its factors are smooth of dimension \(\dim T_i=c\), the same for each row by genericity.

The \(h\)-space \(\ker D\) lies in this direct sum. Pair the differentiated equations with any \(u\in\ker D\), summing over \(i\). The term from \(\dot P\) vanishes, and the \(\dot x_i\) are arbitrary. Projection of \(\ker D\) to each row is injective by Theorem~\ref{th:interp} on the other rows. Hence \(c\ge h\).

The subspace \(L=D(\bigoplus_i T_i)\) is constant along a general local fibre of \(\Gamma\). To see this, take \(K\) smooth on the closure of the image, where \(\mathrm d\Gamma\) maps onto its tangent space, as holds generically in characteristic zero. Inside \(K^\perp\), the annihilator of all \(\dot P\bmod K\) from this tangent space is precisely \(L\). Indeed write an element of \(K^\perp\) as \(Du\) and pair as above. Vanishing for every variation means \(u_i\in T_i\) for each \(i\). In particular, moving just one point along its critical locus changes the moment vector within \(L\), by integration.

If \(c=h\), then \(\dim L=nc-h=(n-1)c\). After removing the last row, the images of the remaining \(T_i\) already span \(L\) by Theorem~\ref{th:interp}. Thus every polynomial critical at the first \(n-1\) points is constant on each of the corresponding local critical loci of \(K\). Its Hessian must vanish as a quadratic form on each \(T_i\) there.

This is impossible over the reals. Take a sum of univariate polynomials of degree \(r\) in the separate coordinates, each having at least two nondegenerate local minima by choosing \(r-1\) distinct real roots of its derivative and the appropriate sign. The resulting \(2^d\) or more strict minima persist under small perturbations. By Theorem~\ref{th:mon} one can take \(n-1\) of them in the dense open set allowing a general last point. All the rank and smoothness conditions used above hold on a Zariski open set defined over the reals. Choose a real last point there. At the first minimum the positive definite Hessian cannot vanish on the nonzero real tangent space \(T_1\). This proves the assertion.
\end{proof}

Does the gradient matrix already have full column rank on \(n_d\) general points in all sufficiently large dimensions at each fixed degree \(r\ge4\)? By Theorem~\ref{th:ceil} it suffices to prove this along an unbounded sequence with integer \(A_d\). A positive answer would select the finite alternative in Theorem~\ref{th:main} at equality.

\phantomsection
\medskip\noindent Eren Ercan\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}
\end{document}